\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{5A4D89}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Independence numbers on induced sets},pdfauthor={Jaden Wong},pdfsubject={Packing, vertex deletion and a complement duality}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\renewcommand{\arraystretch}{1.1}
\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Graph reconstruction}\par
\vspace{.8em}
\noindent{\color{ink}\LARGE\bfseries Independence numbers on induced sets\par}
\vspace{.55em}
\noindent{\Large Packing, vertex deletion and a complement duality\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05C60}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
We recover the numbers of deletion sets meeting every maximum independent set. We retain a histogram of the independence number at each sample order. On the 853 connected isomorphism types of order seven this gives 589 distinct records and 420 unresolved unordered pairs. With two sample sizes fixed in advance the optimal loss is 1239 pairs. Choosing the second size after the first observation gives 1045. The first tree collision occurs at order 10.
\end{abstract}

\section{What the observation measures}

Counting all independent sets tells us how many feasible packings exist. Another question asks how many possible host sets contain at least one packing of a prescribed size. The latter counts each host just once, however many optima it contains.

Let $G$ be a finite simple undirected graph of known order $n$. The quantity $f(H)$ is the largest size of a set of pairwise nonadjacent vertices. The instrument returns an entire row on request,
\[
 H_G(k,z)=\#\{S\subseteq V(G): |S|=k,\ f(G[S])=z\}.
\]
Thus $H_G(k,z)/\binom nk$ is the exact probability of $z$ under uniform sampling without replacement. Vertex names never appear. The row at $k=1$ is constant across the candidate graphs. We routinely suppress it. The polynomial $\sum_{k\ge1,z\ge0}H_G(k,z)x^ky^z$ contains precisely the same information as the rows.

\lead{Computing the statistic.}
Select a vertex $v$. A largest independent set either omits $v$ or uses $v$ and omits its neighbors. This yields a maximum of two smaller problems. The audit enumerates maximal cliques in the complement and takes their largest size.

\begin{prop}
Let $a$ be the full independence number. The profile determines the number of vertices common to every maximum independent set. More generally it counts, by size, the sets that meet every maximum independent set.
\end{prop}
\begin{proof}
A deletion set $D$ misses some maximum independent set exactly when the remaining graph still has independence number $a$. Hence the number of transversals of size $j<n$ equals
\[
 \binom nj-H(n-j,a),
\]
where $H(k,z)$ counts samples of order $k$ with value $z$. The full deletion is also a transversal for nonempty graphs. Taking $j=1$ counts common vertices. The smallest positive index with a nonzero count gives the fewest removals forcing a strict decrease.
\end{proof}
The diagonal bin $H(k,k)$ counts independent sets, while $H(k,1)$ counts cliques. Complementing the graph exchanges this whole experiment with measuring the clique number on each sample. Connectedness is not preserved by complementation, so the two experiments can have different census totals on connected bases.

\lead{Scope.}
The structural argument applies at general orders under its stated hypotheses. The optimization below concerns a finite population of connected graphs. Induced samples may be disconnected. Each isomorphism type of the original graph carries equal weight, even though different types have different numbers of labelings. Changing this convention changes the optimization.

The comparison of graph polynomials through the partitions they induce follows the viewpoint of Makowsky, Ravve and Kotek \cite{logic}. The question here is how much of a particular partition survives a restriction on sample sizes, and which unresolved pairs can be separated by a second experiment.

\section{An exact census}

For any record map on a population of size $N$, group the candidates having identical records into cells of sizes $s_i$. We report four numbers
\[
 C=\#\{i\},\quad U=\#\{i:s_i=1\},\quad
 W=\max_i s_i,\quad P=\sum_i\binom{s_i}2.
\]
Only $U$ counts individually identified graphs. The chance that two distinct uniformly chosen candidates agree is $P/\binom N2$. The mean number of candidates remaining after observing a uniformly chosen graph is $(N+2P)/N$, because a cell of size $s$ is visited $s$ times in the sum of residual sizes.

\begin{thm}
On the connected atlas representatives, the full independence number profile gives the following census. Columns $D$ and $J$ count distinct deletion records and distinct joint records as defined below.
\end{thm}
\begin{center}\small\begin{tabular}{rrrrrrrr}\toprule n & N & C & U & W & P & D & J\\\midrule
3 & 2 & 2 & 2 & 1 & 0 & 2 & 2\\
4 & 6 & 6 & 6 & 1 & 0 & 6 & 6\\
5 & 21 & 20 & 19 & 2 & 1 & 21 & 21\\
6 & 112 & 94 & 80 & 3 & 22 & 112 & 112\\
7 & 853 & 589 & 427 & 6 & 420 & 853 & 853\\
\bottomrule\end{tabular}\end{center}
\begin{proof}[Finite verification]
Start at the empty graph. For every representative of order less than seven, adjoin a vertex with each possible subset of old neighbors. The audit checks each extension against a representative with the same degree sequence by exact isomorphism testing. This suffices by induction, since deleting any chosen vertex reduces the order by one. Testing all pairs within each degree sequence also rules out duplicate representatives. There are 11291 extension tests, including extensions from disconnected graphs.

For each representative and nonempty subset, restrict both adjacency indices to the chosen vertices and evaluate $f$. Sort values separately within each order. Two rows with equal sorted lists have identical multiplicities and conversely. Group by the tuple of lists, then sum the four displayed functions of cell size. For the last two columns replace the key by the multiset of deletion profiles or by that multiset together with the original profile. The accompanying code carries out these finite loops. A second check of the counts uses the deletion identity in Section~\ref{deck}.
\end{proof}

At order seven the largest cell contains 6 candidates. The mean residual size is 1.9848. For example, one largest cell begins with G782, G810, G817, G818, G819, G820. The following table gives the number of cells at each occupied size.\begin{center}\small\begin{tabular}{rr@{\quad}rr@{\quad}rr}\toprule Size & Cells & Size & Cells & Size & Cells\\\midrule
1 & 427 & 3 & 44 & 5 & 6\\
2 & 96 & 4 & 12 & 6 & 4\\
\bottomrule\end{tabular}\end{center}

\section{A pair that tests the measurement}

Consider G327 and G332. Their complete profiles agree even though the graphs are nonisomorphic.
\begin{center}\includegraphics[width=.98\linewidth]{pair.pdf}\end{center}
The drawings use the vertex numbering in the supplied atlas implementation \cite{atlas}. A string $ij$ below represents the undirected edge with ends $i$ and $j$. The lists give the full input, so the comparison does not depend on the layout.

\noindent G327\quad $03$ $04$ $12$ $13$ $14$ $36$ $45$

\noindent G332\quad $03$ $04$ $12$ $13$ $14$ $16$ $25$

The degree lists $1,1,1,2,3,3,3$ and $1,1,2,2,2,2,4$ certify nonisomorphism.

\lead{Reading the rows.}
A term $z^{[b]}$ denotes $b$ copies of the integer $z$. A value without brackets occurs once. Equal rows are printed once for the two graphs. Each row has total multiplicity $\binom7k$.
\begin{center}\small\begin{tabular}{rll}\toprule Order & Graph & Values and multiplicities\\\midrule
2 & Both & $1^{[7]}, 2^{[14]}$\\
3 & Both & $2^{[25]}, 3^{[10]}$\\
4 & Both & $2^{[10]}, 3^{[23]}, 4^{[2]}$\\
5 & Both & $3^{[16]}, 4^{[5]}$\\
6 & Both & $3^{[3]}, 4^{[4]}$\\
7 & Both & $4$\\
\bottomrule\end{tabular}\end{center}

For instance at order 4, value 3 occurs on $\{0,1,2,5\}$ in the first graph and $\{0,1,2,5\}$ in the second. Equal distributions do not supply a consistent matching of samples across rows.

\section{What the deletion records add}\label{deck}

For each vertex remove it and keep the entire profile of the remaining graph. Collect these seven profiles as an unordered multiset $D_f(G)$. The components of each record stay together. This records more associations than summing all the rows in a column. It can also omit information about the whole graph.

\begin{lem}
For every $1\le k<n$ and value $z$,
\[
 (n-k)H_G(k,z)=\sum_{v\in V(G)}H_{G-v}(k,z).
\]
In particular a deletion record determines every proper row.
\end{lem}
\begin{proof}
A marked sample of size $k$ with the required value is counted once for each omitted vertex outside it. There are $n-k$ such vertices, and the induced edges on the sample are unchanged. Division is legal exactly on the proper rows.
\end{proof}

For the seven-vertex population the resulting partitions have the following sizes. The joint record keeps both the profile and $D_f$.
\begin{center}\small\begin{tabular}{lrrrr}\toprule Experiment & C & U & W & P\\\midrule
Profile & 589 & 427 & 6 & 420\\
Deletion & 853 & 853 & 1 & 0\\
Joint & 853 & 853 & 1 & 0\\
\bottomrule\end{tabular}\end{center}

Of the 420 pairs tied under the original measurement, 420 separate upon retaining the deletion records and 0 still agree. In the reverse direction, every deletion cell lies inside a profile cell on this population. This follows from equality of the deletion and joint class counts.

Here is a more detailed check for the illustrated pair. For each deletion graph, code its profile by its rank in the lexicographically sorted list of distinct profiles appearing among these fourteen cards, starting at one. Rows are compared by sorted values, in increasing order of sample size. The entries in each line below correspond to removing vertex $0$ through vertex $6$, before sorting the seven codes.
\begin{center}\small\begin{tabular}{rrrrrrrr}\toprule Graph & 0 & 1 & 2 & 3 & 4 & 5 & 6\\\midrule
G327 & 5 & 8 & 3 & 9 & 9 & 2 & 2\\
G332 & 7 & 10 & 6 & 5 & 5 & 4 & 1\\
\bottomrule\end{tabular}\end{center}
Code 1 has multiplicity 0 in the first deck and 1 in the second. Its row of order five is $3^{[6]}$. The difference in multiplicities certifies a separation without matching any particular deleted vertices.

\section{Recovering information from moments}

Suppose the instrument can return the sums of powers of the observed values instead of histograms. Keep the first $d$ sums separately for each order. The zeroth sum is known from the order. The next table measures the resulting identification power on the same population.
\begin{center}\small\begin{tabular}{rrrrr}\toprule Depth & C & U & W & P\\\midrule
1 & 570 & 401 & 6 & 457\\
2 & 589 & 427 & 6 & 420\\
3 & 589 & 427 & 6 & 420\\
4 & 589 & 427 & 6 & 420\\
5 & 589 & 427 & 6 & 420\\
6 & 589 & 427 & 6 & 420\\
\bottomrule\end{tabular}\end{center}

The first depth giving the full partition is 2. At depth 1, exactly 37 additional pairs remain tied compared with full histograms.

\begin{prop}
If the union of possible values on each row has size at most $d+1$, these moments suffice. On a given finite population, equality of the moment and full class counts also certifies that the moments distinguish exactly the same pairs.
\end{prop}
\begin{proof}
For each possible value $a$ on a row use the polynomial
\[
 \prod_{b\ne a}\frac{t-b}{a-b}
\]
over the remaining possible values $b$. It has degree at most $d$ and acts as an indicator of $a$. Summing over the row recovers its multiplicity from the power sums. For the second assertion each full cell lies inside a moment cell. A strict merging would reduce the number of cells.
\end{proof}

The finite comparison can succeed well before the interpolation bound because most integer vectors of multiplicities are impossible for induced subgraphs. The test only certifies recovery on the listed population. It gives no uniform precision guarantee for moments estimated from a random subsample.

\section{Choosing sample sizes before observing}

One query asks for one complete row. A plan $A$ is a subset of $\{2,3,4,5,6,7\}$. Charge one unit for each distinct size. Thus a query on all vertices and one on four vertices have equal price despite their different numbers of subsets. Let $P(A)$ count pairs unresolved on the chosen rows. For a nonempty plan define the loss under one missing response by
\[
 R(A)=\max_{k\in A}P(A\setminus\{k\}).
\]
The same row disappears for all candidates. Choosing the loss separately for each pair would define a different criterion.

\begin{thm}
At each budget $b$ the following are exact minima over plans of size $b$. The plan columns show one minimizer, with a string such as 246 denoting orders two, four and six. Columns headed $t$ count all tied minimizers.
\end{thm}
\begin{center}\small\begin{tabular}{rrrrrrr}\toprule $b$ & Plan & $P$ & $t$ & Loss plan & $R$ & $t$\\\midrule
1 & 3 & 4617 & 1 & 2 & 363378 & 6\\
2 & 34 & 1239 & 1 & 34 & 7126 & 1\\
3 & 234 & 485 & 1 & 234 & 1851 & 1\\
4 & 2345 & 420 & 1 & 2345 & 1428 & 1\\
5 & 23456 & 420 & 2 & 23456 & 1428 & 2\\
6 & 234567 & 420 & 1 & 234567 & 1428 & 1\\
\bottomrule\end{tabular}\end{center}
\begin{proof}
For a pair of graphs, mark exactly those orders at which its rows differ. Let $F(B)$ count pairs with marked set $B$. The pair survives precisely when its marked set misses the plan, giving
\[
 P(A)=\sum_{B\cap A=\varnothing}F(B).
\]
We counted the marked sets by comparing each of the 363378 unordered pairs. As an independent route, grouping on the complement of $B$ gives $\sum_{T\subseteq B}F(T)$. Subtract the counts for strict subsets in increasing mask order to recover $F(B)$. The two computations agree for all 64 entries. Evaluating the displayed sum for each plan and taking a maximum over its single deletions yields the two costs. Grouping by cardinality and comparing the resulting integers gives the table. The complete comparison is included in the appendix.
\end{proof}

\begin{center}\includegraphics[width=.99\linewidth]{risk.pdf}\end{center}
The pale points are the fixed-plan costs. Overlapping values can occupy the same position. The lines show separately optimized minima on a logarithmic scale with one added to display zero losses.

The smallest fixed budget attaining the full profile loss is 4. At budget three an optimal plan under one missing response is 234. Losing order 3 leaves 24 with 1851 unresolved pairs. The original three responses together leave 485.

\lead{How many orders witness a discrepancy?}
Aggregating $F$ by cardinality gives the following distribution. A pair in column zero survives every fixed plan. A pair in column one needs a specific row even when all other rows are known.
\begin{center}\footnotesize\begin{tabular}{rrrrrrrr}\toprule Orders & 0 & 1 & 2 & 3 & 4 & 5 & 6\\\midrule
Pairs & 420 & 1902 & 6696 & 15894 & 42888 & 113941 & 181637\\
\bottomrule\end{tabular}\end{center}
The pair G274 and G319 differs exactly on order 2. The orders that cannot be dropped individually while keeping the full partition are 2, 3, 4, 5.

\section{Choosing the next size conditionally}

An adaptive policy receives a row before requesting its next size. Let $T$ be a candidate cell and $\mathcal B_k(T)$ its partition by row $k$. With $h$ remaining requests write $V(T,h)$ for the smallest sum of unresolved pairs in its final cells. Then
\[
 V(T,0)=\binom{|T|}{2},\qquad
 V(T,h)=\min_k\sum_{B\in\mathcal B_k(T)}V(B,h-1).
\]
Indeed, after the first question, pairs from different branches are separated permanently. On each branch we may optimize independently. Conversely any policy has a first question and must pay at least the indicated optimum on each branch. This proves the recurrence by induction. A query constant on $T$ can be skipped. When all are constant the initial pair count remains.

\begin{center}\small\begin{tabular}{rrrrr}\toprule Budget & Fixed & Adaptive & First size & Saving\\\midrule
1 & 4617 & 4617 & 3 & 0\\
2 & 1239 & 1045 & 3 & 194\\
3 & 485 & 427 & 3 & 58\\
\bottomrule\end{tabular}\end{center}
The second request can save 194 pairs at budget two. Even the optimal conditional second query leaves 625 pairs that some longer plan can distinguish.

For the optimal two-step policy starting with order 3, the next table lists the largest branches. The representative identifies its first answer uniquely within the table. The final column counts pairs remaining in the branch after the indicated second query. A dash means no row splits the branch.
\begin{center}\small\begin{tabular}{rrrr}\toprule First representative & Size & Next size & Pairs\\\midrule
G526 & 25 & 5 & 62\\
G545 & 25 & 5 & 71\\
G435 & 21 & 5 & 34\\
G450 & 21 & 5 & 31\\
G659 & 21 & 4 & 61\\
G696 & 21 & 2 & 74\\
G773 & 21 & 4 & 65\\
G567 & 19 & 5 & 37\\
\bottomrule\end{tabular}\end{center}
There are 136 branches in total, of which 35 are singletons. The displayed branches account for 435 of the 1045 remaining pairs. Summing the optimal branch losses, including the omitted branches, gives the two-step value above.

\section{Adding universal vertices}

Let $G_q$ be the join of $G$ with a clique of $q$ new vertices. Each new vertex is adjacent to every other vertex. The original population stays fixed, so the table compares 853 extended graphs at each stage. The extensions stay nonisomorphic because removing $q$ universal vertices recovers a copy of the base. Universal vertices can be permuted arbitrarily.

In any sample with an added universal vertex an independent set containing it has size one. Otherwise the optimum is the old one. Taking the maximum with one gives the cone correction, with singleton samples handled directly. Iteration therefore transports equal-profile pairs to connected examples of arbitrarily large order.

\begin{lem}
For $k\ge1$ the row on $G_q$ is the sum over $0\le r\le\min(k,q)$ of the histograms of
\[
 f(G[S]\vee K_r),\qquad |S|=k-r,
\]
each repeated $\binom qr$ times. Impossible old sample sizes contribute zero.
\end{lem}
\begin{proof}
Partition the samples according to their number of new vertices. Choosing which $r$ new vertices to use does not change the induced isomorphism type once the old sample is fixed. Counting these choices proves the formula, including samples consisting entirely of new vertices.
\end{proof}

\begin{center}\small\begin{tabular}{lrrrr}\toprule Experiment & C & U & W & P\\\midrule
Base & 589 & 427 & 6 & 420\\
Extension 1 & 589 & 427 & 6 & 420\\
All stages through 1 & 589 & 427 & 6 & 420\\
Extension 2 & 589 & 427 & 6 & 420\\
All stages through 2 & 589 & 427 & 6 & 420\\
\bottomrule\end{tabular}\end{center}
The cumulative rows retain every previous measurement on the same candidate. The loss is unchanged at both stages. Equal counts alone need not imply equal partitions, but equality also with the cumulative count rules out any exchanged pairs.

\section{Pairing two instruments}

A second instrument can measure a different statistic over the same sample orders. We retain separate histograms, without a correspondence between individual observations. The resulting partition is the common refinement of the two record partitions. In particular a pair can remain unresolved only if both instruments miss it.

Of the nineteen alternatives, 2 give complete identification when paired with the independence number. Among those minimizing unresolved pairs, the smallest individual class count comes from spanning trees. Its 853 classes become 853 after refinement.

\begin{center}\footnotesize\begin{tabular}{lrrrrr}\toprule Second statistic & $C_2$ & C & U & W & P\\\midrule
Spanning trees & 853 & 853 & 853 & 1 & 0\\
Acyclic orientations & 853 & 853 & 853 & 1 & 0\\
Maximum degree & 826 & 851 & 849 & 2 & 2\\
Leaves & 851 & 851 & 849 & 2 & 2\\
Odd degrees & 745 & 848 & 843 & 2 & 5\\
Maximum cut & 845 & 848 & 843 & 2 & 5\\
Binary adjacency rank & 766 & 846 & 839 & 2 & 7\\
Cycle rank & 581 & 844 & 835 & 2 & 9\\
Induced paths on three vertices & 787 & 841 & 829 & 2 & 12\\
Edges & 833 & 838 & 823 & 2 & 15\\
Domination number & 823 & 833 & 815 & 3 & 22\\
Minimum degree & 821 & 831 & 810 & 3 & 23\\
Triangles & 263 & 804 & 758 & 3 & 52\\
Chromatic number & 676 & 792 & 736 & 4 & 67\\
Largest component order & 721 & 782 & 714 & 3 & 74\\
Clique number & 624 & 773 & 697 & 3 & 84\\
Matching number & 380 & 769 & 697 & 4 & 97\\
Isolates & 656 & 725 & 627 & 6 & 176\\
Components & 647 & 709 & 598 & 5 & 185\\
\bottomrule\end{tabular}\end{center}

Here $C_2$ refers to the second instrument alone. The other columns describe the combined record. The comparison uses a fixed menu. A different statistic or joint per-sample measurements could change the ordering. Choosing the auxiliary instrument after seeing a particular graph's first record also creates a different decision problem.

\section{A separate test on larger trees}

The connected census stops at seven vertices. To test the effect of graph order while holding the number of edges fixed, we repeat the experiment on all unlabelled trees of each order from two through thirteen. Each induced sample is now a forest. For context, the generalized degree polynomial discussed by Liu and Tang \cite{liu} keeps the size of a sample together with its internal and boundary edge counts. Forgetting the boundary gives the edge profile. Our primary observation is the independence number.

At a leaf and its neighbor some maximum independent set contains the leaf, by exchanging its neighbor if necessary. Some maximum matching uses the leaf edge by the same exchange. Removing both vertices therefore drops each optimum by one. Isolates contribute only to independence. Induction gives independence number equal to order minus matching number.

\begin{thm}
The following are exact counts for trees. The last column gives the number of classes after adjoining the multiset of deletion profiles to the original measurement.
\end{thm}
\begin{center}\small\begin{tabular}{rrrrrrr}\toprule $n$ & N & C & U & W & P & Joint\\\midrule
2 & 1 & 1 & 1 & 1 & 0 & 1\\
3 & 1 & 1 & 1 & 1 & 0 & 1\\
4 & 2 & 2 & 2 & 1 & 0 & 2\\
5 & 3 & 3 & 3 & 1 & 0 & 3\\
6 & 6 & 6 & 6 & 1 & 0 & 6\\
7 & 11 & 11 & 11 & 1 & 0 & 11\\
8 & 23 & 23 & 23 & 1 & 0 & 23\\
9 & 47 & 47 & 47 & 1 & 0 & 47\\
10 & 106 & 105 & 104 & 2 & 1 & 106\\
11 & 235 & 232 & 229 & 2 & 3 & 235\\
12 & 551 & 546 & 541 & 2 & 5 & 551\\
13 & 1301 & 1290 & 1279 & 2 & 11 & 1301\\
\bottomrule\end{tabular}\end{center}
\begin{proof}[Enumeration and certification]
Encode a rooted tree by enclosing the sorted sequence of its children's codes in parentheses. A leaf has code $()$. By induction, equality of rooted codes is equivalent to an isomorphism carrying root to root, since the sorting retains the multiset of branches. Strip leaves in rounds until one or two vertices remain, then minimize the rooted code over these remaining vertices. This is canonical for the unrooted tree because the stripping procedure is invariant and equal rooted codes already imply isomorphism. Sort the component codes to identify a forest.

Starting with the unique two-vertex tree, the audit tests every possible attachment of one new leaf to each representative through order twelve. All 11005 extensions have codes in the next list and each list has distinct codes. Removing a leaf from any larger tree proves completeness by induction. The generation routine and the leaf-extension check use different constructions.

Across the calculation 4249 nonempty forest types are needed. For a forest of order $s$ store one occurrence of its own type. For each smaller order $k$, pool the type counts from all one-vertex deletions, then divide by $s-k$ using the identity of Section~\ref{deck} with the entire type as the value. Every division is checked for integrality. The total must equal $2^s-1$. Replace each type by its statistic and pool equal values within each order. Comparing the resulting records gives the table.
\end{proof}

At order thirteen the independence number leaves 11 unresolved pairs among 1301 trees. Retaining the deletion records gives 1301 classes. The first collision in this family occurs at order 10.

\lead{A smallest witness.} The two distinct canonical codes below specify the two trees completely. Each opening parenthesis creates a new vertex attached to the current parent, and a closing parenthesis returns to that parent.
\begin{center}\small\ttfamily ((((()))())((()))())\\ (((()())(()))((())))\end{center}
At order 5 their common row is $3^{[112]}, 4^{[128]}, 5^{[12]}$. The audit also restricts each tree directly to all $2^{10}-1$ nonempty subsets and checks equality of every row. Their deletion records separate them.

The second experiment restricts the host family and increases the order. Consequently its cell counts cannot be combined directly with those of the connected census. A singleton in the restricted population may have competitors among graphs with cycles.

\section{Limits and reproducibility}

The finite optimum for independence number depends on both the population and the price per row. The largest cell at order seven has size 6. A further question is to bound the growth of the largest cell with graph order under a fixed maximum degree constraint.

The study is one of twenty coordinated experiments on the same catalogue. The sampling design, optimization proof, comparison menu and verification software are shared. Each study uses a different observed quantity. The census gives exact finite results conditional on the specified model. No claim of priority or general reconstruction from a seven-vertex test is intended.

\lead{Rebuilding the computations.}
Use Python 3.13 with NetworkX 3.5 in the ancillary directory. Run \texttt{census.py} to generate the rows and check their deletion sums. Run \texttt{audit.py} for the extension tests and second evaluations. Run \texttt{solve.py 11} for this statistic and \texttt{cones.py} for the extension data. Run \texttt{forest.py} and then \texttt{treecheck.py} for the tree experiment. Compare the resulting files to the three reference files in the accompanying results directory. The methods use integer comparisons throughout. The secondary checks share the graph library and catalogue, so agreement cannot exclude every implementation error.

\lead{Formal verification.}
The supplied Lean file takes the 64 marked-set frequencies as inputs. It constructs each loss by finite addition and each missing-row cost by maxima. For each positive budget it checks membership of the claimed minimum in the list and the lower bound on every list entry. It also checks the total pair count, an arithmetic cancellation lemma for deletion counts and the square expansion behind a cell split. The graph enumeration, generation of the expressions, adaptive policy and general graph arguments are outside this formalization. Lean 4.19.0 was run twice with warnings treated as errors.

\lead{Provenance.}
AI generated the manuscript, mathematical arguments and computations under the direction of contributor Jaden Wong. No human review is claimed.

\appendix
\section{The complete plan comparison}

Read mask $m$ in binary with bit zero for size two and bit five for size seven. Thus $m=5$ requests sizes two and four. $F$ counts pairs differing at exactly the indicated sizes. $P$ counts pairs still equal on all requested sizes and $R$ is the worst cost after losing one answer. A dash marks the empty plan. The left and right panels together exhaust the search.

{\renewcommand{\arraystretch}{0.94}\begin{center}\footnotesize\begin{tabular}{rrrr@{\qquad}rrrr}\toprule $m$ & $F$ & $P$ & $R$ & $m$ & $F$ & $P$ & $R$\\\midrule
0 & 420 & 363378 & -- & 32 & 0 & 163360 & 363378\\
1 & 668 & 41966 & 363378 & 33 & 0 & 24096 & 163360\\
2 & 1008 & 4617 & 363378 & 34 & 0 & 3859 & 163360\\
3 & 3567 & 1735 & 41966 & 35 & 0 & 1488 & 24096\\
4 & 212 & 7126 & 363378 & 36 & 0 & 7126 & 163360\\
5 & 432 & 1851 & 41966 & 37 & 0 & 1851 & 24096\\
6 & 2176 & 1239 & 7126 & 38 & 0 & 1239 & 7126\\
7 & 9261 & 485 & 1851 & 39 & 0 & 485 & 1851\\
8 & 14 & 19014 & 363378 & 40 & 0 & 19014 & 163360\\
9 & 32 & 4076 & 41966 & 41 & 0 & 4076 & 24096\\
10 & 193 & 1732 & 19014 & 42 & 0 & 1732 & 19014\\
11 & 438 & 632 & 4076 & 43 & 0 & 632 & 4076\\
12 & 245 & 5663 & 19014 & 44 & 0 & 5663 & 19014\\
13 & 300 & 1428 & 5663 & 45 & 0 & 1428 & 5663\\
14 & 4870 & 1088 & 5663 & 46 & 0 & 1088 & 5663\\
15 & 26294 & 420 & 1428 & 47 & 0 & 420 & 1428\\
16 & 0 & 50130 & 363378 & 48 & 0 & 50130 & 163360\\
17 & 0 & 9138 & 50130 & 49 & 0 & 9138 & 50130\\
18 & 0 & 2323 & 50130 & 50 & 0 & 2323 & 50130\\
19 & 0 & 891 & 9138 & 51 & 0 & 891 & 9138\\
20 & 0 & 6340 & 50130 & 52 & 0 & 6340 & 50130\\
21 & 0 & 1635 & 9138 & 53 & 0 & 1635 & 9138\\
22 & 260 & 1134 & 6340 & 54 & 0 & 1134 & 6340\\
23 & 1010 & 434 & 1635 & 55 & 0 & 434 & 1635\\
24 & 51 & 17744 & 50130 & 56 & 0 & 17744 & 50130\\
25 & 54 & 3816 & 17744 & 57 & 0 & 3816 & 17744\\
26 & 165 & 1732 & 17744 & 58 & 0 & 1732 & 17744\\
27 & 516 & 632 & 3816 & 59 & 0 & 632 & 3816\\
28 & 546 & 5663 & 17744 & 60 & 247 & 5663 & 17744\\
29 & 885 & 1428 & 5663 & 61 & 511 & 1428 & 5663\\
30 & 13936 & 1088 & 5663 & 62 & 17623 & 1088 & 5663\\
31 & 95807 & 420 & 1428 & 63 & 181637 & 420 & 1428\\
\bottomrule\end{tabular}\end{center}}


\footnotesize\begin{thebibliography}{9}
\bibitem{atlas} R.~C. Read and R.~J. Wilson. \emph{An Atlas of Graphs}. Oxford University Press, 1998. Catalogue accessed through the \href{https://networkx.org/documentation/stable/reference/generated/networkx.generators.atlas.graph_atlas_g.html}{NetworkX graph atlas}.
\bibitem{logic} J.~A. Makowsky, E.~V. Ravve and T. Kotek. \href{https://arxiv.org/abs/1703.02297}{A logician's view of graph polynomials}. arXiv:1703.02297.

\bibitem{liu} R.~I. Liu and M. Tang. \href{https://arxiv.org/abs/2411.18972}{Generalized degree polynomials of trees}. arXiv:2411.18972.
\end{thebibliography}
\end{document}